\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks,pdftitle={Periodic stability for two linear modes under a minimum dwell time},pdfauthor={Haibo Lu}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title[Periodic stability for two linear modes]{Periodic stability for two linear modes under a minimum dwell time}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{December 20, 2026}
\begin{document}
\begin{abstract}
Suppose successive switches between two real linear modes are at
least $\delta>0$ apart. Does asymptotic stability under each admissible
periodic law imply uniform exponential stability under all admissible
laws? We prove that it does in dimension two. In dimension three,
for each $\delta>0$, we construct two Hurwitz matrices for which
all admissible periodic laws are exponentially stable, yet their
growth exponents have supremum zero. One admissible nonperiodic law
has a solution bounded away from zero.
\end{abstract}
\maketitle

\section{Two modes and the role of dimension}\label{sec:statement}

Let $\Phi_\sigma$ be the transition matrix of $\dot x=A_{\sigma(t)}x$,
$A_0,A_1\in\R^{d\times d}$. Fix $\delta>0$. A right-continuous
piecewise constant law $\sigma$ is admissible if successive switches
satisfy $t_{j+1}-t_j\ge\delta$ \cite[(2.2)]{BS}. Equivalently, each
$[a,a+\delta)$ contains at most one actual switch. The pattern
$0,1,0$ in one window violates this rule but meets the literal bound
of two distinct values in \cite[\S4, p.~27]{BM}.

Suppose all solutions tend to zero under every admissible periodic law,
including constants. Does this \emph{periodic asymptotic stability}
imply \emph{uniform exponential stability}? We seek common constants
$C,\gamma>0$ such that
\begin{equation}\label{eq:exp}
     \norm{\Phi_\sigma(t,s)}\le C e^{-\gamma(t-s)}
       \qquad(t\ge s\ge0,\ \sigma\text{ admissible}).
\end{equation}

Bochi and Morris \cite[Theorem~3.9]{BM} proved this implication up to
dimension three for arbitrary measurable convex combinations of
finitely many real generators. With a minimum dwell time, fewer
periodic laws enter the hypothesis. The answer now depends on dimension.

\begin{theorem}\label{thm:answer}
Fix $\delta>0$.
\begin{enumerate}
\item In dimension three there are two real Hurwitz matrices without
a common proper nonzero invariant subspace for which every admissible
periodic law is exponentially stable. All admissible transition matrices
are uniformly bounded. For one admissible nonperiodic law there is a
solution with $\inf_{t\ge0}\norm{x(t)}>0$.
\item In dimension two, for two real matrices, periodic asymptotic
stability implies \eqref{eq:exp}.
\end{enumerate}
\end{theorem}

For a $T$-periodic law $\sigma$ with period matrix $P=\Phi_\sigma(T,0)$,
decay is equivalent to $\rho(P)<1$. Applying \eqref{eq:exp} over $n$
periods gives $\rho(P)^n\le Ce^{-\gamma nT}$, hence
$T^{-1}\log\rho(P)\le-\gamma$. For our pair in part~(1),
Proposition~\ref{prop:threshold} gives
\[
    T^{-1}\log\rho(P)<0 \quad\text{for each admissible }(\sigma,T),
    \qquad \sup_{\sigma,T} T^{-1}\log\rho(P)=0 .
\]

For a bounded set of generators under a dwell constraint, Boarotto
and Sigalotti \cite[Theorem~29]{BS} express the maximal Lyapunov
exponent as the supremum of the exponents of trajectories whose
switching law and projective direction share a period.
By Theorem~\ref{thm:answer}(1) our pair has maximal exponent zero.
No admissible periodic law attains it. In the proof of
Proposition~\ref{prop:threshold} we construct nonconstant admissible
laws $\sigma_j$ of periods $T_j$ with
\[
       T_j\longrightarrow\infty,\qquad
       \rho(\Phi_{\sigma_j}(T_j,0))\longrightarrow 1.
\]

Keeping both generators fixed, we obtain \eqref{eq:exp} for every
minimum spacing greater than $\delta$. For every $0<b<1$, some
periodic law with spacing at least $b\delta$ has $\rho(P)>1$
(Proposition~\ref{prop:threshold}). Thus our pair fails the periodic
hypothesis under the literal window condition in
\cite[\S4, p.~27]{BM}, which every two-mode law satisfies.

Gurvits \cite[pp.~48--49]{G} records E.~S.~Pyatnicki's discrete-time
question whether products tend to zero along every matrix sequence
if they do so along every periodic one. Shorten et al.\
\cite[\S4.10]{Shorten} discuss the continuous-time problem.
If switches are restricted to $\delta\Z$, each step uses $e^{\delta A_0}$
or $e^{\delta A_1}$. Our pair then satisfies \eqref{eq:exp}
(Proposition~\ref{prop:grid}).

Since the modes alternate, we encode aperiodicity in the holding
times. We combine a damped rotation with a diagonal contraction.
An admissible cycle with $\rho(P)=1$ would require each diagonal
interval to last exactly $\delta$ and each rotation angle to lie in
one of two intervals, labelled $0$ and $1$.

For these angles, cutting each diagonal interval $\delta/2$ before
its end gives matrices close to multiples of a rank-one projection.
We find trajectories preserving a common norm at these cuts.
If $\rho(P)=1$, one such trajectory would have a periodic code.
By comparing end vectors we rule out the occurrence of both $0w0$
and $1w1$ for any word $w$, even when the angles in the two copies
of $w$ are optimized independently. As in the discrete Sturmian
constructions of \cite{HMST,MS}, all such trajectories have the same
frequency of ones. We choose the damping to make this frequency
irrational.

In the plane suppose that periodic asymptotic stability holds but
\eqref{eq:exp} fails. We find a norm $N$ and a trajectory with
$N(x)=1$ at every switch. If infinitely many durations exceed
$\delta$ by a fixed positive amount, we can vary one duration to
match two nearby directions and return to an earlier state.
Otherwise a limit trajectory alternates at the minimum dwell time.
Both cases contradict periodic asymptotic stability.

\noindent\textbf{Organization.}
Section~\ref{sec:pair} defines the pair and bounds the transitions
between cuts.
Sections~\ref{sec:extreme}--\ref{sec:comparison} compare trajectories
after optimizing the rotation angles. Section~\ref{sec:freq} chooses
an irrational frequency and proves Theorem~\ref{thm:answer}(1).
Section~\ref{sec:numeric} determines the parameters and the exact
dwell threshold. Section~\ref{sec:plane} proves part~(2) independently.

\noindent\textbf{Conventions and notation.}
The first interval may be truncated at zero. All results also hold
if it must last at least $\delta$. We use the maximum norm and its
induced operator norm unless otherwise specified. Logarithms are
natural and $\rho$ denotes the spectral radius.
Until Section~\ref{sec:plane} we measure time in units of $\delta$
unless we specify physical time. The physical generators are the
dimensionless generators divided by $\delta$. States and covectors are
columns paired by transpose. The rightmost factor acts first.

\section{A damped rotation and a diagonal contraction}\label{sec:pair}

We first define a one-parameter family. The diagonal contraction
will normalize the largest growth per pair of intervals. We will show
directly that the normalization controls all real holding times.

\begin{construction}\label{con:pair}
Put $\omega=5\pi/6$, $\eps=10^{-40}$ and $z=1/400$. Let
$D=\diag(1,\eps,\eps^2)$, $Q=D^{1/2}$ and
\begin{equation}\label{eq:data}
 S=\begin{pmatrix}1&-1&-z\\0&1/100&z/100\\1&0&1\end{pmatrix},
 \qquad J=\begin{pmatrix}0&-1&0\\1&0&0\\0&0&0\end{pmatrix}.
\end{equation}
For $1/10\le\lambda\le3/5$ the two generators in time units of $\delta$ are
\begin{equation}\label{eq:pair}
    A=\omega(S^{-1}JS-\lambda I),\qquad
    B=\log D-(\log R_\lambda)I ,
\end{equation}
where the diagonal logarithm is entrywise on the diagonal and the
positive number $R_\lambda$ is defined in \eqref{eq:R} below.
\end{construction}

For $c=\cos\theta$, $s=\sin\theta$, direct multiplication gives
\begin{equation}\label{eq:M}
 \begin{split}
 M(\theta)&=S^{-1}e^{\theta J}S
     =\begin{pmatrix} F&V&zV\\ W&Z&z(Z-1)\\1-F&-V&1-zV\end{pmatrix},\\
 F&=c+100s,\qquad V=-100.01s,\\
 W&=z(c-1)+100.25s,\qquad Z=c-100.250025s.
 \end{split}
\end{equation}
Every entry of $M$ and of its first three derivatives has absolute
value at most $110$. For an $A$-interval of length $\theta/\omega$
followed by a $B$-interval of length $u$, where $\theta\ge\omega$
and $u\ge1$, the transition in the basis with matrix $Q$ is
\begin{equation}\label{eq:step}
 Q^{-1} e^{u B} e^{(\theta/\omega) A} Q
    = R_\lambda^{-u}D^{u-1} e^{-\lambda\theta} Q M(\theta)Q .
\end{equation}
Since $e^{B/2}=R_\lambda^{-1/2}Q$, this same matrix in the original
coordinates equals
\begin{equation}\label{eq:cut}
 e^{(u-1/2)B} e^{(\theta/\omega)A} e^{B/2}.
\end{equation}
Thus it is the transition from half a time unit before the end of
the preceding $B$-interval to half a unit before the end of the
current one. Its first entry is proportional to $F$. We keep two
intervals of angles on which this entry is large.

Write $\phi=\arctan(1/100)$, so $F=\sqrt{10001}\sin(\theta+\phi)$.
Let $I_0$ be the part of $[\omega,\pi-\phi]$ with $F\ge25$ and
$I_1$ the part of $[\pi-\phi,2\pi-\phi]$ with $F\le-25$.
Put $\cI=I_0\cup I_1$ and $\sigma_i=(-1)^i$. For $\theta\in I_i$
define
\begin{equation}\label{eq:H}
 H_\lambda(\theta)=\sigma_i e^{-\lambda\theta}QM(\theta)Q,\qquad
             m_\lambda=\max_{\theta\in\cI} e^{-\lambda\theta}|F(\theta)|.
\end{equation}
The sign leaves norms and spectral radii of products unchanged.
Let
\begin{equation}\label{eq:R}
 R_\lambda=\sup_{n\ge1,\,\theta_1,\ldots,\theta_n\in\cI}
       \rho\big(H_\lambda(\theta_n)\cdots H_\lambda(\theta_1)\big)^{1/n}.
\end{equation}
This is a finite number since the single factors are bounded.
The maxima of $e^{-\lambda\theta}|F(\theta)|$ on the two intervals
occur respectively at $\omega$ and
\begin{equation}\label{eq:peak}
         \theta_1^*(\lambda)=\pi+\arctan(1/\lambda)-\phi.
\end{equation}
This follows by differentiating the logarithm. In particular
$m_\lambda\ge (50-\sqrt3/2)e^{-\pi/2}>10$.

We use an elementary bound for matrices close to a rank-one projection.
It applies uniformly to arbitrarily many factors.

\begin{lemma}\label{lem:dom}
Let $h=10^{-18}$. Suppose every factor is a real $3\times3$ matrix
with positive $(1,1)$ entry,
and after division by that entry every other entry has absolute value
at most $h$. Any nonempty product $P$ has $P_{11}>0$, and every other
entry is at most $2hP_{11}$ in modulus. It has a positive simple
dominant eigenvalue and
\begin{equation}\label{eq:dominance}
 (1-2h)P_{11}\le\rho(P),\qquad \norm{P}\le1.01\,\rho(P).
\end{equation}
Its right and left eigenvectors for this eigenvalue can be scaled to
have first entry one and other entries at most $4h$ in modulus.
\end{lemma}

\begin{proof}
After normalization a factor maps each $(1,v^\top)^\top$,
$\norm v\le2h$, to a positive multiple of another such vector.
Indeed the first coordinate is at least $1-4h^2$ and the others
are bounded by $h+4h^2$ in modulus. Applying this observation also
to the transposes proves the first column and first row bounds for
the normalized product. The lower $2\times2$ block has the same
entry bound by induction. On multiplying a normalized product on
the left by a normalized factor, each new entry in this block has
modulus at most $6h^2$ before dividing by a number at least $1-4h^2$.

The first Gershgorin disk of $P/P_{11}$ has radius at most $4h$,
and the other two lie in $|\xi|\le6h$. The isolated disk contains
one eigenvalue of algebraic multiplicity one, real by conjugation
and at least $1-4h$. Its right eigenvector
with first entry one has remaining coordinates of modulus at most
$2h/(1-8h)<4h$, by the last two rows. The same holds for the
left eigenvector. Substituting in the first row improves the lower
bound to $1-16h^2\ge1-2h$. The norm bound follows from the row sums.
\end{proof}

For $\theta\in\cI$, $u\ge1$, the factors $D^{u-1}H_\lambda(\theta)$
satisfy Lemma~\ref{lem:dom}, since $110\sqrt\eps/25<h$. In particular
\begin{equation}\label{eq:Rbound}
     (1-2h)m_\lambda\le R_\lambda\le(1+2h)m_\lambda .
\end{equation}
The upper bound follows from the norms of individual factors.
Both matrices in \eqref{eq:pair} are Hurwitz. They have no common
nonzero proper invariant subspace. Such a space would be a coordinate
subspace since $B$ is diagonal with distinct entries, whereas every
off-diagonal entry of $S^{-1}JS=M'(0)$ is nonzero.

\begin{proposition}\label{prop:reduce}
Every nonempty product of matrices in \eqref{eq:step} has norm at most
$1.01$ and spectral radius at most one.
Its spectral radius can equal one only if all $u=1$, all
$\theta\in\cI$ and the corresponding product attains \eqref{eq:R}.
\end{proposition}

\begin{proof}
First take all $\theta\in\cI$ and use the signed factors
$R_\lambda^{-u}D^{u-1}H_\lambda(\theta)$. At $u=1$ for all factors
the spectral radius is at most one by definition. To vary a single
$u$, rotate the factors so that this factor is leftmost, without
changing the eigenvalues. For the resulting product $P$,
$P'=(\log D-(\log R_\lambda)I)P$. Differentiating the simple
dominant eigenvalue and using the left and right eigenvectors $l,r$
from Lemma~\ref{lem:dom} gives
\[
 \frac{d}{du}\log\rho(P)
  =-\log R_\lambda+\frac{l^\top(\log D)r}{l^\top r}
  \le -\log R_\lambda+
       \frac{48h^2|\log\eps|}{1-32h^2}<0.
\]
In fact the derivative is less than $-2$ by \eqref{eq:Rbound}, so
the spectral radius is at most $\exp(-2\sum_j(u_j-1))$.
The norm assertion on this set follows from
\eqref{eq:dominance}.

For $\theta\ge\omega$ outside $\cI$, the scalar
$e^{-\lambda\theta}|F(\theta)|$ is at most $0.75m_\lambda$.
Up to $2\pi-\phi$ this follows from $|F|<25$ and $F(\omega)>49$.
For later angles, subtract a positive integer multiple of $\pi$ to
return to $[\pi-\phi,2\pi-\phi]$. On this interval the undelayed
maximum is attained in $I_1$, and $e^{-\pi/10}<0.75$.
The other entries of $QM(\theta)Q$ have modulus at most $110\sqrt\eps$.
Hence \eqref{eq:step} has norm at most
$(0.75m_\lambda+330\sqrt\eps)/R_\lambda<0.8$ in this case.
A product containing $k\ge1$ such factors has at most $k+1$ strings
of the preceding type. Its norm is at most $1.01^{k+1}0.8^k<1$.
\end{proof}

The function $\lambda\mapsto R_\lambda$ is continuous. Indeed each
product in \eqref{eq:R} changes by the scalar
$\exp(-\Delta\lambda\sum_j\theta_j)$, so $\log R_\lambda$ is
$2\pi$-Lipschitz. We henceforth abbreviate $H=H_\lambda$,
$R=R_\lambda$ and write $T(\theta)=H(\theta)/R$ on $\cI$.

\section{Extremal trajectories and their end vectors}\label{sec:extreme}

We next characterize the pairs of vectors on which a sequence of
normalized matrices can avoid contraction. The transpose evolution
gives a constraint at the future end of each finite segment.

\begin{definition}\label{def:extreme}
For fixed $\lambda$, consider any norm $N$ satisfying
\begin{equation}\label{eq:norm}
    \norm v\le N(v)\le1.01\norm v,\qquad
    N(T(\theta)v)\le N(v)\quad(\theta\in\cI).
\end{equation}
A two-sided trajectory $(v_j,\theta_j)_{j\in\Z}$ is extremal for $N$ if
$\theta_j\in\cI$, $v_{j+1}=T(\theta_j)v_j$ and $N(v_j)=1$ at every
index. Its code is the binary sequence $b_j$ with $\theta_j\in I_{b_j}$.
\end{definition}

There is always such a norm. Take $N(v)=\sup_P\norm{Pv}$ over all
products of the $T(\theta)$, including $I$. Proposition~\ref{prop:reduce}
gives \eqref{eq:norm}. The following argument works for every norm in
\eqref{eq:norm}.

\begin{lemma}\label{lem:extreme}
An extremal trajectory exists. For every such trajectory there are
covectors $l_j$ satisfying
\begin{equation}\label{eq:dual}
 l_j=T(\theta_j)^\top l_{j+1},\qquad
 N^*(l_j)=l_j^\top v_j=1
\end{equation}
for all $j$, where $N^*$ denotes the dual norm.
If a product of $n$ normalized factors has spectral radius one,
there is an extremal trajectory periodic with that list of angles.
\end{lemma}

\begin{proof}
If the maximum induced $N$-norm over all products of some length $m$
were $b<1$, then every length-$n$ product $P$ would satisfy
$\rho(P)^k\le b^{\fl{kn/m}}$ for all $k\ge1$. This would give
$\rho(P)^{1/n}\le b^{1/m}$, contrary to \eqref{eq:R}. Since $\cI$ is
compact, there are arbitrarily long trajectories with both endpoints
on the unit sphere of $N$ and hence every intermediate state there.
Centering them and taking a diagonal subsequence yields a two-sided
trajectory. To get \eqref{eq:dual}, choose a supporting functional
at a distant positive index and pull it back by the transposes. The
pairing stays one and the dual norm cannot increase. Pass to a diagonal
subsequence again. Finally, a product of spectral radius one has
eigenvalue one by Lemma~\ref{lem:dom}. Repeating the product on a
unit eigenvector gives the periodic trajectory.
\end{proof}

For two-dimensional columns $x$ put
\begin{equation}\label{eq:lift}
 E=\diag(\eps,\eps^2),\qquad
 e(x)=Q\binom{1}{x},\qquad \widehat x=\binom{1}{Ex},
 \qquad \cK=[-10,10]^2 .
\end{equation}
An extremal trajectory and its covectors, after a common change of
sign if needed, have the form
\begin{equation}\label{eq:directions}
         v_j=a_j e(x_j),\qquad l_j=d_j e(y_j),\qquad
         a_j,d_j>0,\quad x_j,y_j\in\cK .
\end{equation}
Indeed \eqref{eq:M}--\eqref{eq:Rbound} give
\[
 0<T(\theta)_{11}\le\frac{1}{1-2h},\qquad
 |T(\theta)_{ik}|\le\frac{4.4 Q_{ii}Q_{kk}}{1-2h}
                   \quad ((i,k)\ne(1,1)).
\]
The same bounds hold for the transpose.
Since $1/1.01\le\norm{v_j}\le1$ and
$1\le\norm{l_j}_1\le1.01$, applying one step in each direction
bounds the last two coordinates in modulus by $5Q_{ii}$.
The first coordinates have modulus greater than $0.98$. Their signs
are preserved by the updates and agree by \eqref{eq:dual}.

For any interval of indices $j,\ldots,j+m-1$ and trial angles $t_k\in\cI$,
\begin{equation}\label{eq:opt}
 l_{j+m}^\top T(t_{m-1})\cdots T(t_0)v_j
 \le 1 .
\end{equation}
Equality holds at the actual angles. This follows from
\eqref{eq:norm}--\eqref{eq:dual}. The inequality also holds with the
two unit end vectors taken from different extremal trajectories for
the same norm. We will show that some such replacements would strictly
increase the product of two pairings if both codes contained certain
patterns.

\section{Optimizing an angle and comparing two segments}\label{sec:comparison}

We keep the past and future vectors in the box $\cK$ from
\eqref{eq:lift}. First we show that the effect of changing the past
vector on the new outgoing direction has a fixed sign in its first
slope coordinate. This sign must persist when an angle is reoptimized.

\subsection{One angle with prescribed end vectors}\label{sub:angle}

For columns $u,v$ varying freely in $[-10\eps,10\eps]^2$ define
\[
 \Psi(\theta,u,v)= (1,v^\top)M(\theta)\binom1u .
\]
For $i=0,1$ let $\Theta_i(u,v)$ maximize
\begin{equation}\label{eq:scalar}
                \log|\Psi(\theta,u,v)|-\lambda\theta
                     \qquad(\theta\in I_i).
\end{equation}
We justify uniqueness below. For $x,y\in\cK$ let $\tau_i(x,y)=\Theta_i(Ex,Ey)$.
With $\pi((a,b,c)^\top)=(b/a,c/a)^\top$ for $a\ne0$, define
\begin{equation}\label{eq:fg}
 f_i(x,y)=\pi(M(\tau_i)\widehat x),\qquad
 g_i(x,y)=\pi(M(\tau_i)^\top\widehat y).
\end{equation}
The subscripts on $f_i,g_i$ are branch indices. We denote their
components by superscripts in parentheses.

\begin{lemma}\label{lem:local}
The maximizers in \eqref{eq:scalar} are unique and smooth in $u,v,\lambda$.
One has $\Theta_0=\omega$, and $\Theta_1$ is interior with
$\Theta_1(0,0)=\theta_1^*(\lambda)$. The maps $f_i,g_i$ take values
in $[-5,5]^2$. All their component derivatives in $x_k$ or $y_k$
are bounded in modulus by $10^6\eps^k$ for $k=1,2$. Moreover
\begin{equation}\label{eq:positive}
                 \partial_{x_1} f_i^{(1)}(x,y)>10^{-5}\eps .
\end{equation}
For any $x,y,x',y'\in\cK$,
\begin{equation}\label{eq:separation}
 \begin{split}
       f_0^{(1)}(x,y)-f_1^{(1)}(x',y')&>0.01,\\
       g_0^{(1)}(x,y)-g_1^{(1)}(x',y')&<-0.01 .
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Step 1. Location and regularity.}
For derivatives in $\theta$ of orders zero through three, $\Psi$
differs from $F$ by at most $5000\eps$ by \eqref{eq:M}.
On $\cI$, $|\Psi|>24$ and its sign is $\sigma_i$ on $I_i$.
All partial derivatives through order three of $\Psi$ are bounded
in modulus by $120$, including mixed derivatives. The second derivative
in \eqref{eq:scalar} is
$\Psi''/\Psi-(\Psi'/\Psi)^2<-0.99$ since $F''=-F$. On $I_0$ the
first derivative at $\omega$ is negative. On $I_1$ it is positive
at the left endpoint and negative at the right endpoint, since there
$F'/F$ is respectively greater than $3$ and less than $-3$.
This proves uniqueness. At the interior critical point
\[
         \Psi'-\lambda \Psi=0,\qquad
          |\Psi''-\lambda \Psi'|>24
\]
by $|F|\ge25$ and $\Psi'=\lambda \Psi$. Thus the implicit function
theorem applies. Each first partial derivative of $\Theta_i$ in $u,v$
is bounded by $20$. Each second partial derivative is bounded by
$5000$, since $240(1+20)^2/24<5000$.

The same estimates $120$ and $24$ for numerators and denominators
in \eqref{eq:fg} bound the ratios in modulus by $5$, even with the
angle fixed anywhere in $\cI$. Before substituting $\Theta_i$, their
first and second partial derivatives in $u,v,\theta$ are bounded by
$30$ and $400$. For example, differentiating the product of the
ratio and the denominator twice gives the second bound
$(120+2\cdot30\cdot120+5\cdot120)/24\le400$.
After the substitution the corresponding bounds are
$30\cdot21$ and $400\cdot21^2+30\cdot5000$, both less than $10^6$.
Scaling $u=Ex$, $v=Ey$ gives the asserted derivative upper bounds.

\textbf{Step 2. Sign of the derivative.}
Compute the derivative with respect to $u_1$ before scaling, at $u=v=0$.
At a fixed angle it equals
\begin{equation}\label{eq:minor}
      \frac{FZ-VW}{F^2}=\frac{1-10001s/40000}{F^2}
\end{equation}
for the first component of the output in \eqref{eq:fg}. This is the
full derivative on $I_0$. On $I_1$, differentiating the stationarity
equation $\partial_\theta\log|\Psi|=\lambda$ gives
$\partial_{u_1}\Theta_1=(V/F)'/(1+\lambda^2)$ at zero. The chain rule
therefore adds
\[
     \frac{(W/F)'(V/F)'}{1+\lambda^2}
\]
at $\theta_1^*(\lambda)$, since $(\log|F|)''=-1-\lambda^2$ there.
In fact $(1+\lambda^2)F^2=10001$ at this angle and
\[
  W'F-WF'=100+c/4-s/400,\qquad
  V'F-VF'=-10001/100.
\]
The sum with \eqref{eq:minor} simplifies to
\begin{equation}\label{eq:effective}
                -\frac{1}{400F}>0\qquad(\theta=\theta_1^*(\lambda)).
\end{equation}
In both cases the derivative at zero is greater than $2\cdot10^{-5}$
by $|F|\le101$. It changes by at most $40\eps\cdot10^6$ across the
box by Step~1. This proves \eqref{eq:positive} after scaling.

\textbf{Step 3. Separation.}
At $u=v=0$ the first output and input slopes are
\[
        \frac W F=1+z-\frac{c+z}{F},\qquad
        \frac V F=-1.0001\left(1-\frac cF\right).
\]
At $\omega$ one has $c<-0.86$ and $49<F<50$. At
$\theta_1^*(\lambda)$ one has $c<-0.09$ and $F<0$. The two differences
in \eqref{eq:separation} at zero are therefore respectively greater
than $0.016$ and less than $-0.016$. Step~1 extends the inequalities
with the stated margins to the whole box.
\end{proof}

\subsection{Optimization along a word}\label{sub:word}

We next propagate the sign in \eqref{eq:positive} through any number
of intervening choices. The upper bounds on the other derivatives
control the change in the optimal angles.
For a chronological binary word $w=i_0\cdots i_{m-1}$ define
\begin{equation}\label{eq:G}
 G_w(x,y)=
 \max_{t_j\in I_{i_j}}
  \log\big(e(y)^\top T(t_{m-1})\cdots T(t_0)e(x)\big).
\end{equation}
All pairings here are positive. Indeed every prescribed angle maps
$e(x)$ to a positive multiple of $e(x')$, $x'\in[-5,5]^2$,
by Step~1 of Lemma~\ref{lem:local}. The transpose has the same
property. Also $e(y)^\top e(x)=1+y^\top E x>0$ on $\cK$.
For the empty word use the logarithm of this last expression.

At a maximizing list of angles, let $x_j$ be the forward slopes from
$x_0=x$ and $y_j$ the backward slopes from $y_m=y$ using the transpose.
When all other angles are fixed, the pairing to maximize is a positive
constant times $e^{-\lambda t_j}|\Psi(t_j,Ex_j,Ey_{j+1})|$, since
$Q e(x)=\widehat x$. Thus \eqref{eq:scalar} gives
\begin{equation}\label{eq:system}
 \begin{split}
     t_j&=\tau_{i_j}(x_j,y_{j+1}),\\
     x_{j+1}&=f_{i_j}(x_j,y_{j+1}),\qquad
     y_j=g_{i_j}(x_j,y_{j+1}).
 \end{split}
\end{equation}
This system has a unique solution. Indeed, use the last line to update
the unknown slopes simultaneously, keeping $x_0,y_m$ fixed. By
Lemma~\ref{lem:local} this maps the product box into itself with
Lipschitz constant at most
\begin{equation}\label{eq:kappa}
                           \kappa=10^7\eps
\end{equation}
in the maximum norm. A maximum exists by compactness, so the solution
gives the unique maximizing list. It depends smoothly on $x,y$ by
the implicit function theorem. Write $f_w(x,y)=x_m$, $g_w(x,y)=y_0$
for the solution. For nonempty $w$ the derivatives of the full list of
unknown slopes with respect to the boundary data have operator norm
at most $\kappa/(1-\kappa)\le2\kappa$, by differentiating the fixed
point equation. For the empty word $f_w=x$ and $g_w=y$.

Consider the cone of increments
\[
      \cC=\{v\in\R^2:v_1>0,\ |v_2|\le10^{12}v_1\}.
\]
The following inequality compares optimal values for crossed end
vectors, allowing every angle in the segment to change.

\begin{lemma}\label{lem:cross}
For every finite word $w$, including the empty word, one has
\[
       D_xD_y G_w(x,y)[v,k]>0
              \qquad(x,y\in\cK,\ v,k\in\cC).
\]
\end{lemma}

\begin{proof}
First, $D_x f_w$ maps $\cC$ into $\cC$. For one symbol,
\eqref{eq:positive} and Lemma~\ref{lem:local} imply that
$a=D_xf_i\,v$ satisfies
\[
 a_1\ge(10^{-5}-10^{18}\eps)\eps v_1,\qquad
 |a_2|\le(10^6+10^{18}\eps)\eps v_1,
 \qquad |a_2|\le 2\cdot10^{11} a_1 .
\]
For $w=iu$ with $u$ nonempty let $x'$ and $y'$ be the two slopes
between $i$ and $u$. Equation \eqref{eq:system} gives
$x'=f_i(x,y')$, $y'=g_u(x',y)$ and $f_w=f_u(x',y)$. Hence
\begin{equation}\label{eq:chain}
       D_x f_w=(D_x f_u)(I-D_y f_i\,D_x g_u)^{-1}D_x f_i ,
\end{equation}
at the indicated arguments. The middle factor differs from $I$
in norm by at most $8\kappa^2$, using the derivative bound after
\eqref{eq:kappa}. Acting on $a$, it changes each component by at
most $8\kappa^2\cdot 2\cdot10^{11}a_1<10^{-3}a_1$. Its output still
belongs to $\cC$. This proves the assertion by induction, with the
identity for the empty word.

When differentiating \eqref{eq:G} in $y$, each optimizing angle is
either fixed at $\omega$ or an interior critical point. Thus
\[
         D_yG_w(x,y)[k]=\frac{k^\top E f_w}{1+y^\top E f_w}.
\]
Set $b=D_x f_w\,v$ and $d=1+y^\top E f_w$. The mixed derivative is
\[
              \frac{k^\top E b}{d}
          -\frac{(k^\top E f_w)(y^\top E b)}{d^2}.
\]
Here $0.99<d<1.01$ and $k,b\in\cC$, so the numerator of the first
term is at least $\eps k_1b_1(1-10^{24}\eps)$.
The other numerator has modulus at most $121\eps^2 k_1 b_1$ since
$\norm y,\norm{f_w}\le10$. This proves strict positivity.
\end{proof}

We can now exclude a pair of patterns in the codes of extremal
trajectories, even when the patterns occur on different trajectories.

\begin{proposition}\label{prop:balance}
For fixed $\lambda$ and $N$ as in \eqref{eq:norm}, any two factors of
the same length in the collection of all extremal codes differ in their
counts of ones by at most one.
\end{proposition}

\begin{proof}
If this fails, choose a shortest pair witnessing the failure. As the
difference in counts in each proper prefix and each complementary
suffix is at most one, both differences must be one at every split.
The pair therefore has the form $0w0$ and $1w1$.

For the occurrence $iwi$ let $a_i e(x_i)$ be the state just before
$w$, and $d_i e(y_i)$ the covector just after $w$. Use the signs in
\eqref{eq:directions}. By \eqref{eq:opt} the actual angles optimize
each finite segment, in particular each bounding symbol. Thus $x_i$
is an output of $f_i$ and $y_i$ an output of $g_i$. By
\eqref{eq:separation}, $x_0-x_1$ and $y_1-y_0$ belong to $\cC$,
since second components differ by at most $20$. Integrating the mixed
derivative in Lemma~\ref{lem:cross} from $x_1$ to $x_0$ and from
$y_0$ to $y_1$ gives, even for the empty word,
\begin{equation}\label{eq:crossed}
    G_w(x_0,y_0)+G_w(x_1,y_1)
          <G_w(x_0,y_1)+G_w(x_1,y_0).
\end{equation}
The four maxima in \eqref{eq:crossed} are taken independently.
Yet $G_w(x_i,y_j)+\log a_i+\log d_j\le0$ by \eqref{eq:opt},
with equality for $i=j$. The scalar terms cancel in the comparison,
contradicting \eqref{eq:crossed}.
\end{proof}

\section{Choosing the frequency and proving the counterexample}\label{sec:freq}

Proposition~\ref{prop:balance} gives the same limiting frequency of
ones to all extremal codes for a given norm. To vary the damping
parameter, we need this frequency to be independent of the norm.

\begin{lemma}\label{lem:frequency}
There is a continuous function $\nu:[1/10,3/5]\to[0,1]$ such that
for every extremal code at $\lambda$ and every factor of length $n$
its count $k$ of ones satisfies
\begin{equation}\label{eq:balance}
                            |k-n\nu(\lambda)|\le1 .
\end{equation}
Moreover $\nu(1/10)=1$ and $\nu(3/5)=0$.
\end{lemma}

\begin{proof}
\textbf{Step 1. Existence and norm independence.}
For fixed $\lambda,N$, let $m_n,M_n$ be the minimum and maximum
counts over all length-$n$ factors of extremal codes. Any subsequential
limit of the frequency along an extremal code belongs to
$[m_n/n,M_n/n]$ for every $n$, by splitting into successive
length-$n$ blocks and a remainder. These intervals have length at most
$1/n$ by Proposition~\ref{prop:balance}. This proves uniqueness and
\eqref{eq:balance} for this norm.

For two norms $N,N'$ satisfying \eqref{eq:norm}, take a trajectory
extremal for $N$. The numbers $N'(v_j)$ decrease weakly as $j$
increases and are bounded below by $1/1.01$. A limit of translates
toward positive infinity is still extremal for $N$ and has constant
positive $N'$-norm. A single rescaling makes it extremal for $N'$.
Thus both norms give the same frequency.

\textbf{Step 2. Continuity.}
If $\lambda_j\to\lambda$, choose corresponding norms and two-sided
extremal trajectories. The norms are uniformly Lipschitz and bounded
on compact sets by \eqref{eq:norm}, and the states and angles are in
fixed compact sets. From any subsequence extract a further subsequence
on which the norms converge locally uniformly and the trajectories
converge at every integer index. The limit norm satisfies
\eqref{eq:norm} at $\lambda$ by continuity of $R_\lambda$, and the
limit trajectory is extremal. Since $I_0,I_1$ are disjoint compact
intervals, the codes agree eventually on each fixed finite window.
Applying \eqref{eq:balance} on arbitrarily long windows proves
convergence of the frequencies to $\nu(\lambda)$.

\textbf{Step 3. Endpoint values.}
At $\lambda=1/10$ the maximum of $e^{-\lambda\theta}|F(\theta)|$
on $I_0$ is less than $50$. On $I_1$ its value at $3\pi/2-\phi$ is
greater than $60$. At $\lambda=3/5$ the maximum on $I_0$ exceeds $10$,
whereas on $I_1$ it is below $9$ since $\theta_1^*(3/5)>4.1$ and
$101e^{-(3/5)4.1}<9$. These bounds also follow from the Taylor series
for the exponential and $\arctan(5/3)=\pi/4+\arctan(1/4)$.
By \eqref{eq:Rbound}, the induced $N$-norm of $T(\theta)$ on the
smaller branch at each endpoint is at most
$1.01(1+2h)\,0.9/(1-2h)<1$. No extremal trajectory can use that
branch.
\end{proof}

We can now specify the damping that excludes all periodic laws from
the set of extremal trajectories.

\begin{construction}\label{con:lambda}
Set $\alpha=(\sqrt5-1)/2$ and
\begin{equation}\label{eq:lambda}
       \lambda_*=\min\{\lambda\in[1/10,3/5]:\nu(\lambda)=\alpha\}.
\end{equation}
The set is compact and nonempty by Lemma~\ref{lem:frequency}.
Use $\lambda=\lambda_*$ in \eqref{eq:pair} and take $A/\delta,B/\delta$
as the physical generators. Section~\ref{sec:numeric} will show
that the set in \eqref{eq:lambda} is a singleton.
\end{construction}

\begin{proof}[Proof of Theorem~\ref{thm:answer}(1)]
For a nonconstant periodic law choose a period starting at an actual
switch into $A$. Period matrices at different phases are similar by
periodicity and invertibility. Since there are two modes, the period
is a list of complete pairs as in \eqref{eq:step}, with every duration
at least one in the chosen time units. If its spectral radius were at
least one, Proposition~\ref{prop:reduce} would give equality and all
$u=1$, $\theta\in\cI$. Each factor in \eqref{eq:step} would then be
$(-1)^iT(\theta)$ for $\theta\in I_i$. The product of the $T(\theta)$
would still have spectral radius one. Lemma~\ref{lem:extreme} would
then give a periodic extremal code, contrary to the irrational frequency
in \eqref{eq:lambda}. Constant laws decay since both generators are
Hurwitz.

On any observation interval, mark a point half a time unit before the
end of each $B$-interval bounded by two switches in the observation
interval. Between consecutive marks we have exactly \eqref{eq:cut}.
The transition from the first mark to the last has norm at most
$1.01$ by Proposition~\ref{prop:reduce}. Each of the two remaining
pieces contains at most one $A$-interval, since any two would have
a marked $B$-interval between them. The same holds for the entire
interval if there are no marks. For $t\ge0$,
\begin{equation}\label{eq:semigroups}
          \norm{e^{tA}}\le330e^{-t/10},\qquad
          \norm{e^{tB}}\le e^{-t/10}
\end{equation}
by \eqref{eq:M} and \eqref{eq:Rbound}. Hence the common bound is
$1.01\cdot330^2$.

Finally take an extremal trajectory with code $b$ and set $x(0)=Qv_0$.
In physical time, for each $j\ge0$ use $A/\delta$ for
$\delta\theta_j/\omega\ge\delta$ and then $B/\delta$ for $\delta$.
At the end of $n$ pairs,
\eqref{eq:step} and \eqref{eq:H} give
\[
 s_n=\delta\sum_{j=0}^{n-1}(1+\theta_j/\omega),\qquad
 x(s_n)=(-1)^{\sum_{j=0}^{n-1}b_j}Qv_n .
\]
By \eqref{eq:directions}, $\norm{Qv_n}=\norm{v_n}=a_n\ge1/1.01$.
From $t\in[s_n,s_{n+1}]$ to $s_{n+1}$ at most one interval of each
mode remains. Hence \eqref{eq:semigroups} gives
$\norm{x(s_{n+1})}\le330\norm{x(t)}$. Thus
$\norm{x(t)}\ge1/(1.01\cdot330)$ for all $t\ge0$, ruling out
\eqref{eq:exp}. A period of the law would make the $A$-durations
and hence their branch labels eventually periodic, contrary to
\eqref{eq:balance} with $\nu(\lambda_*)=\alpha$.
\end{proof}

\section{Computing the two real parameters}\label{sec:numeric}

The proof of the counterexample uses only existence of the frequency
in \eqref{eq:lambda}. We next express $\lambda_*$ and $\log R_{\lambda_*}$
using a scalar zero and phase averages with explicit error bounds.
This will also specify a particular nondecaying law.

\subsection{Slopes determined by a binary sequence}

For any two-sided code $b$ solve \eqref{eq:system} on $\Z$ with no
boundary data. The simultaneous update on bounded sequences of slopes
in $\cK$ is a contraction with constant $\kappa$ in the supremum
norm. Hence the solution exists, is unique and commutes with shifts.
Write $X_j,Y_j,t_j$ for its components. Define
\begin{equation}\label{eq:potential}
 \begin{split}
     L_\lambda(b)&=\log\big|(M(t_0)\widehat X_0)_1\big|-\lambda t_0,\\
     U_\lambda(b)&=t_0 .
 \end{split}
\end{equation}
The subscript $1$ here denotes the first coordinate of a three-vector.
Thus $H_\lambda(t_0)e(X_0)=\exp(L_\lambda(b))e(X_1)$.

For frequency $r\in[0,1]$ and phase $\xi\in[0,1)$ set
\begin{equation}\label{eq:mechanical}
  b_j(r,\xi)=\fl{\xi+(j+1)r}-\fl{\xi+jr}\qquad(j\in\Z).
\end{equation}
Let $\cL_\lambda(r)$ and $\cT_\lambda(r)$ be the integrals over
$\xi\in[0,1)$ of $L_\lambda(b(r,\xi))$ and $U_\lambda(b(r,\xi))$.
These are bounded measurable functions of the phase, as is seen by
iteration from the zero slopes. Use superscript $[m]$ for the versions
computed after $m$ simultaneous updates from zero, evaluating $t_0$
on the resulting slopes. With $\theta_{0}^*=\omega$, the initial
average is
\begin{equation}\label{eq:Lzero}
  \cL_\lambda^{[0]}(r)=(1-r)\ell_0+r\ell_1,\qquad
       \ell_i=\log|F(\theta_i^*)|-\lambda\theta_i^* .
\end{equation}
Likewise $\cT_\lambda^{[0]}(r)=(1-r)\omega+r\theta_1^*$.

\begin{lemma}\label{lem:tails}
For $P=\cL_\lambda$ or $\cT_\lambda$, one has
\begin{equation}\label{eq:tail}
 \max\{\norm{P-P^{[m]}}_\infty,\Lip(P-P^{[m]})\}
     \le E_m:=4\cdot10^6\eps(2m+3)^2\kappa^m .
\end{equation}
Both averages are differentiable in $r$ at irrational arguments.
In particular $p(\lambda)=\partial_r\cL_\lambda(\alpha)$ is the
uniform limit of the continuous functions
$\partial_r\cL_\lambda^{[m]}(\alpha)$ with errors at most $E_m$.
\end{lemma}

\begin{proof}
The $(j+1)$st and $j$th slope iterates differ in supremum norm
by at most $10\kappa^j$. For each component of $x,y$,
$|\partial\tau_i|\le20\eps$ by Lemma~\ref{lem:local}, Step~1.
In the log gain the derivative at fixed angle has modulus at most
$5\eps$, and the derivative in the angle is bounded by $6$.
Consequently the two integrands change by at most
$10^6\eps\kappa^j$ from iterate $j$ to $j+1$.

The change depends only on digits $-j-1,\ldots,j+1$ of
\eqref{eq:mechanical}. For fixed $r$ these digits are constant between
the phase cuts $\{-kr\}$ for $-j-1\le k\le j+2$, where braces denote
fractional part. As $r$ varies, each cut moves affinely until the
order changes or a cut passes through zero. Those events require a
rational $r$ of denominator at most $2j+3$. The integral of the change
is therefore affine between consecutive such rationals. It is
continuous by bounded convergence since at any given $r$ the finite
list of floors is locally constant in $r$ for almost every phase.
Distinct breakpoints are at least $(2j+3)^{-2}$ apart. Thus this
increment of the integral has Lipschitz constant at most
$2\cdot10^6\eps(2j+3)^2\kappa^j$. Summing for $j\ge m$ gives
\eqref{eq:tail} since the ratio of successive bounds is at most
$3\kappa$. At an irrational each finite approximation is locally
affine and the difference quotients of the tail are bounded by $E_m$.
This proves differentiability. The slopes at $\alpha$ of the finite
approximations are continuous in $\lambda$ since the cuts are
independent of $\lambda$.
\end{proof}

\subsection{An equation with a unique zero}

A normalized extremal trajectory will determine where the function
$\cL_\lambda$ takes its maximum. Only the irrational case is needed.

\begin{proposition}\label{prop:lambda}
The unique zero of $p(\lambda)$ on $[1/10,3/5]$ is $\lambda_*$.
More precisely, for $\lambda'<\lambda$ one has
\begin{equation}\label{eq:decrease}
         p(\lambda')-p(\lambda)\ge\lambda-\lambda'.
\end{equation}
Furthermore $\log R_{\lambda_*}=\cL_{\lambda_*}(\alpha)$ and the
sequence $b(\alpha,0)$ in \eqref{eq:mechanical} is an extremal code.
\end{proposition}

\begin{proof}
\textbf{Step 1. Equality at an irrational extremal frequency.}
For any $r$, use the norm $N$ of \eqref{eq:norm} and
\eqref{eq:potential} to obtain
\[
 L_\lambda(b)+\log N(e(X_1))-\log N(e(X_0))\le\log R_\lambda.
\]
The last two terms on the left cancel on integration, since shifting
the code adds $r$ to the phase modulo one. Thus
$\cL_\lambda(r)\le\log R_\lambda$.

At any $\lambda$ with $\nu(\lambda)=\alpha$, fix an extremal code.
By \eqref{eq:balance} every
length-$k$ factor has either $\fl{k\alpha}$ or $\lceil k\alpha\rceil$
ones. Every finite string in this code can be read from
\eqref{eq:mechanical} at some phase. Indeed, if $S_j$ are its partial
sums, including $S_0=0$, the values $S_j-j\alpha$ differ pairwise
by less than one. Taking $\xi=\max_j(S_j-j\alpha)$ gives
$S_j=\fl{j\alpha+\xi}$.

Conversely, fix a word of length $k$ in \eqref{eq:mechanical} at
$r=\alpha$. Shifting the word to the origin and using right continuity
of the finitely many floors, we obtain an open interval of phases with
this prefix. By density of irrational rotations, the backward translates
of this interval cover the circle. A finite subcover gives an $m$ such
that every orbit visits the interval at some step $0\le j\le m$.
Thus every block of length $m+k$ in the extremal code, written in
the form \eqref{eq:mechanical}, contains the whole word.

Fix $\xi$. For each $n$ choose a shift of the extremal trajectory
whose code agrees with $b(\alpha,\xi)$ on $[-n,n]$. By compactness a
subsequence converges at every index. The limit is extremal and has
the prescribed code since $I_0,I_1$ are closed and disjoint. Its
slopes coincide with the unique two-sided solution of
\eqref{eq:system} by \eqref{eq:opt}.
Thus the norm inequality is an equality for every phase and
$\cL_\lambda(\alpha)=\log R_\lambda$. Since the maximum is attained at
the interior point $\alpha$, Lemma~\ref{lem:tails} gives
$p(\lambda)=0$. This applies in particular at $\lambda_*$.

\textbf{Step 2. Dependence on damping.}
For rational $r=k/q$ in lowest terms, the phases give the cyclic
rotations of one period of length $q$, each on a phase interval of
length $1/q$. The slopes and angles also have period $q$ by uniqueness.
Therefore $\cL_\lambda(r)$ equals $1/q$ times the log of the dominant
eigenvalue of $H_\lambda(t_{q-1})\cdots H_\lambda(t_0)$.
Indeed the eigenvector is $e(X_0)$ by \eqref{eq:potential}. Its
eigenvalue is the dominant one by Lemma~\ref{lem:dom} and the
first row bound there, since $e(X_0)$ has first coordinate one
and other coordinates at most $10\sqrt\eps$ in modulus.
The analogous left eigenvectors at the successive cuts are $e(Y_j)$.

More generally, for any prescribed angles in the given branches,
the cyclic forward and backward slopes exist in $\cK$. Indeed, with
fixed angles the slope maps in \eqref{eq:fg} are contractions by
the fixed-angle estimates in Lemma~\ref{lem:local}, Step~1. They
give dominant eigenvectors by the same first row bound.
The partial derivative of the log eigenvalue with respect to $t_j$ is
\begin{equation}\label{eq:cyclicderiv}
 \frac{e(Y_{j+1})^\top H'_\lambda(t_j)e(X_j)}
      {e(Y_{j+1})^\top H_\lambda(t_j)e(X_j)}.
\end{equation}
This follows by cyclically rotating the product and differentiating
the simple eigenvalue, with the prime denoting angle derivative.
At a maximum over the prescribed branches, the first-order conditions
for \eqref{eq:cyclicderiv}, including one-sided conditions at endpoints,
are those of \eqref{eq:scalar} with the two slopes held fixed.
By strict concavity in the angle, each maximizing list therefore
satisfies \eqref{eq:system}. Compactness gives existence and the
contraction gives uniqueness.

This cyclic solution is smooth in $\lambda$. For $b_j=1$ the quotient
in \eqref{eq:cyclicderiv} vanishes by \eqref{eq:scalar}. For $b_j=0$
the angle is fixed. Hence only the explicit exponential damping
contributes to the derivative in $\lambda$, and
\begin{equation}\label{eq:time}
                     \partial_\lambda\cL_\lambda(r)=-\cT_\lambda(r)
                          \qquad(r\text{ rational}).
\end{equation}

By \eqref{eq:tail} with $m=0$ and $\theta_1^*-\omega>1.4$,
$\cT_\lambda(s)-\cT_\lambda(r)\ge s-r$ for $s>r$.
Integrate \eqref{eq:time} at any two rational frequencies $r<s$.
Their secant slope for $\cL_\lambda$ decreases by at least
$\lambda-\lambda'$ between $\lambda'$ and $\lambda$. Taking
$r<\alpha<s$ tending to $\alpha$ gives \eqref{eq:decrease}
and proves uniqueness.
\end{proof}

For explicit evaluation of the averages one may partition the phase
interval at the finitely many cuts in Lemma~\ref{lem:tails}. At each
step write $\Psi(\theta,u,v)=P\cos\theta+Q_1\sin\theta+Z_1$ with
$Q_1>0$. The critical point on the second branch is
\begin{equation}\label{eq:formula}
 \Theta_1=\frac{3\pi}{2}-\arctan\lambda-\arctan(P/Q_1)
       +\arcsin\left(\frac{\lambda Z_1}
        {\sqrt{(P^2+Q_1^2)(1+\lambda^2)}}\right).
\end{equation}
Indeed this solves $\Psi'=\lambda \Psi$ near \eqref{eq:peak}. The
coefficients differ from $1,100,0$ by less than $10^4\eps$ by
\eqref{eq:M}, so the indicated branch applies throughout.
For any trial $\lambda$, \eqref{eq:tail} and \eqref{eq:decrease} give
\[
 |\lambda-\lambda_*|\le
          |\partial_r\cL_\lambda^{[m]}(\alpha)|+E_m .
\]
Thus even a trial interval containing zero in its derivative enclosure
can give a certified error bound. The code $b(\alpha,0)$, the angles
from \eqref{eq:system}, and the initial vector $Qe(X_0)$ specify a
nondecaying trajectory up to a constant factor.

To locate the parameters using just $m=0$, take the trial values
\begin{align*}
 \lambda_0&=0.373709282291498511859605603870,\\
 h_0&=2.916182129297574454547080537702.
\end{align*}
Substituting both decimals for $\lambda_*,\log R_{\lambda_*}$ in
\eqref{eq:pair} gives a uniformly exponentially stable system,
as we prove in Section~\ref{sub:threshold}.
At $\lambda=\lambda_0$ the quantities in \eqref{eq:Lzero} are
\begin{align*}
 \ell_0&=\log(50-\sqrt3/2)-\lambda_0\omega,\\
 \ell_1&=\tfrac12\log\frac{10001}{1+\lambda_0^2}
       -\lambda_0(3\pi/2-\arctan\lambda_0-\phi).
\end{align*}
One obtains
\begin{equation}\label{eq:trial}
   2.7<10^{31}(\ell_0-\ell_1)<2.8,\qquad
   3.5<10^{31}(h_0-\ell_0)<3.6 .
\end{equation}
To check these bounds by rational arithmetic,
enclose $\sqrt3$ between consecutive multiples of $2^{-192}$ and
use $\pi=16\arctan(1/5)-4\arctan(1/239)$. For each arctangent take
the first $64$ terms with the next term as error bound. For a
logarithm extract powers of two and use
$\log x=2\sum_{j\ge0}z^{2j+1}/(2j+1)$ for $1\le x\le2$,
$z=(x-1)/(x+1)$. After $64$ terms the remainder is at most
$(9/4)3^{-129}$.
Since $E_0=3.6\cdot10^{-33}$, \eqref{eq:decrease} gives
$|\lambda_*-\lambda_0|<10^{-30}$. At $\lambda_*$ the two values in
\eqref{eq:Lzero} differ by at most $E_0$, since $p(\lambda_*)=0$.
Consequently
\[
 |\log R_{\lambda_*}-h_0|
 \le 2E_0+\omega|\lambda_*-\lambda_0|+|\ell_0-h_0|
 < 3\cdot10^{-30},
\]
where the last estimate uses
$|\lambda_*-\lambda_0|\le5\cdot10^{-31}+E_0$.

\subsection{Periodic approximation and the exact dwell threshold}\label{sub:threshold}

The phase averages also give a sequence of periodic laws whose
period matrices have spectral radii tending to one. This
locates the example precisely on the boundary in the dwell parameter.

\begin{proposition}\label{prop:threshold}
Keep the generators $A/\delta,B/\delta$ of
Construction~\ref{con:lambda} fixed. The supremum of the period
spectral radii over nonconstant admissible periodic laws is one,
and their exponents $T^{-1}\log\rho(\Phi_\sigma(T,0))$ have supremum
zero. For a lower bound $b\delta$ with $b>1$, \eqref{eq:exp} holds with
\[
      C=1.01\cdot330^2,\qquad
      \gamma=\frac{1-1/b}{25\delta}.
\]
For every $0<b<1$ there is a periodic law obeying this smaller lower
bound with period spectral radius greater than one.
\end{proposition}

\begin{proof}
For $r=k/q$ in lowest terms take the cyclic angles from
\eqref{eq:system} and \eqref{eq:mechanical}, and use $u=1$ in every
pair. By Proposition~\ref{prop:lambda} and its proof, the corresponding
period matrix $P_r$ satisfies
\begin{equation}\label{eq:gap}
 0<-\log\rho(P_r)
    =q\big(\cL_{\lambda_*}(\alpha)-\cL_{\lambda_*}(r)\big).
\end{equation}
The function on the right inside the parentheses is Lipschitz in $r$
by \eqref{eq:Lzero} and \eqref{eq:tail}. There are arbitrarily large
$q$ with $|r-\alpha|<q^{-2}$, for instance ratios of consecutive
Fibonacci numbers. This proves both supremum statements.

To increase the lower bound, first observe that every product in
\eqref{eq:step}, for any $1/10\le\lambda\le3/5$, satisfies
\begin{equation}\label{eq:timebound}
 \norm{P}\le1.01\exp\left(-2\sum_j(u_j-1)
            -\frac1{20}\sum_j(\theta_j-100)_+\right)
\end{equation}
for $u_j\ge1$, where $v_+=\max(v,0)$. Indeed the estimate on strings
with angles in $\cI$ follows from the derivative bound in
Proposition~\ref{prop:reduce}. Each factor outside $\cI$ has norm at
most $0.8e^{-2(u-1)}$ by the same proof, keeping the factor
$R_{\lambda}^{1-u}$. For $\theta>100$ use instead
$330e^{-\theta/10}/R_\lambda<0.8e^{-(\theta-100)/20}$
in the estimate at $u=1$. Combining strings and single factors
gives the displayed bound since $1.01\cdot0.8<1$.

For $u\ge b>1$ one has
$u+\theta/\omega\le41u+(\theta-100)_+/\omega$ and
$u-1\ge(1-1/b)u$. The exponent of decay per pair is therefore at
least $(1-1/b)(u+\theta/\omega)/25$ in the scaled variables.
Use the cuts \eqref{eq:cut} as in the proof of
Theorem~\ref{thm:answer}(1). Each end piece of scaled duration $t$
has norm at most $330e^{-t/10}$ by \eqref{eq:semigroups}. This
proves the asserted common constants.

Finally let $\max\{b,0.99\}<u<1$. The bound by $h$ in
Lemma~\ref{lem:dom} still applies to the normalized entries of
$D^{u-1}H_{\lambda_*}(\theta)$, $\theta\in\cI$, since
$4.4\eps^{0.49}<h$. Hence the derivative of log spectral radius
in each $B$-duration is still less than $-2$ all the way from $1$
down to $u$. Replacing $1$ by $u$ in all $q$ pairs of $P_r$ increases
the log spectral radius by at least $2q(1-u)$. Along the sequence in
\eqref{eq:gap} this gives an unstable period.
\end{proof}

When both trial decimals are used in \eqref{eq:pair}, the damping
in $A$ is set by $\lambda_0$. Relative to the normalized pair at
$\lambda_0$, the extra decay rate in $B$ is $h_0-\log R_{\lambda_0}$.
To estimate it, we first show that
\[
           R_{\lambda_0}\le(1+8h^2)m_{\lambda_0},
                 \qquad h=10^{-18}.
\]
Indeed the dominant eigenvector at each cyclic cut of a product
in \eqref{eq:R}, with first entry one, has remaining entries at most
$4h$ in modulus by Lemma~\ref{lem:dom}. Each factor maps one such
vector to a multiple of the next, by cyclic conjugacy. Its first
coordinate grows by at most $(1+8h^2)m_{\lambda_0}$. Multiplying
around the cycle gives the bound. By \eqref{eq:trial},
$\log m_{\lambda_0}=\ell_0$ and $h_0-\log R_{\lambda_0}>3\cdot10^{-31}$.
Thus the replacement adds more than $3\cdot10^{-31}u$ of log loss
per pair in \eqref{eq:timebound} at $\lambda=\lambda_0$.
Using $u+\theta/\omega\le41u+(\theta-100)_+/\omega$ and the same end
estimates proves \eqref{eq:exp} for these decimal parameters with
$C=1.01\cdot330^2$ and $\gamma=10^{-33}/\delta$.

\subsection{Switching on the grid \texorpdfstring{$\delta\Z$}{of step delta}}

We return to the exact parameters. Only the switch times are restricted
to the grid. The observation times $s,t$ in \eqref{eq:exp} remain arbitrary.

\begin{proposition}\label{prop:grid}
For the pair of Construction~\ref{con:lambda} let
$r_0=\rho(e^B e^A)$ in scaled time. If all changes of mode belong
to $\delta\mathbb Z$, then \eqref{eq:exp} holds with
\[
 C=1.01\cdot330^2,\qquad
 \gamma=\delta^{-1}\min\{-\tfrac12\log r_0,\,1/100\}>0 .
\]
\end{proposition}

\begin{proof}
The all-zero code gives $t_j=\omega$, so \eqref{eq:gap} at $r=0$
reads $-\log r_0=\cL_{\lambda_*}(\alpha)-\cL_{\lambda_*}(0)$.
The strict inequality $r_0<1$ follows from Theorem~\ref{thm:answer}(1)
without evaluating this difference numerically. Between successive
cuts as in \eqref{eq:cut} we have $\theta=k\omega$ with $k,u$ positive
integers. A string of $n$ pairs with $k=u=1$ has norm at most
$1.01 r_0^n$ by Lemma~\ref{lem:dom}. For $k=1$, $u\ge2$ the bound
is $1.01 e^{-2(u-1)}$ by the proof of Proposition~\ref{prop:reduce}.

For $k\ge2$ the norm of \eqref{eq:step} is at most
\[
 e^{-2(u-1)}
 \frac{|F(k\omega)|+330\sqrt\eps}{100(1-2h)}
 e^{-\lambda_*(k\omega-3\pi/2)}
 \le 0.9 e^{-2(u-1)-(k-2)/10}.
\]
Indeed $m_{\lambda_*}\ge100e^{-\lambda_*3\pi/2}$ by evaluating at
$3\pi/2$. Use $|F(2\omega)|<87$, and for $k\ge3$ use
$|F|\le101$, $\lambda_*\ge1/10$ and $3\omega-3\pi/2=\pi$.
Thus for every pair other than $(1,1)$ its norm times $1.01$ is
at most $e^{-(k+u)/100}$. Each such pair can be followed by at
most one maximal string of $(1,1)$ pairs. Allowing for an initial
string gives the prefactor $1.01$ between cuts. Equation
\eqref{eq:semigroups} treats the two ends as before.
\end{proof}

\section{Two modes on the plane}\label{sec:plane}

The proof in the plane uses the freedom to vary any interval of
duration strictly greater than $\delta$. In the projective line,
a small variation of this one real parameter can match a nearby
direction exactly. We now use physical time.

\begin{proof}[Proof of Theorem~\ref{thm:answer}(2)]
Let the two generators be $A_0,A_1$. Both are Hurwitz by the constant
laws. Every nonempty product of the alphabet
\[
            \cB=\{e^{tA_i}:t\ge\delta,\ i=0,1\}\cup\{0\}
\]
has spectral radius less than one. Indeed, without a zero factor the
list can be repeated periodically, merging equal neighboring modes
also across the join. The zero matrix makes $\cB$ compact.

\textbf{Step 1. A common norm at switching instants.}
If the generators share a real invariant line, write them in a common
upper triangular basis with matrix $P$. Let $-\beta<0$ be the largest
diagonal entry of either matrix and let $K$ bound the moduli of the
off-diagonal entries. Variation of constants bounds the transition
in this basis over an interval of length $t$ by $(1+Kt)e^{-\beta t}$.
Thus \eqref{eq:exp} holds with $\gamma=\beta/2$ and
$C=\norm P\norm{P^{-1}}(1+2K/\beta)$.

Otherwise all products of $\cB$ are uniformly bounded. To see this,
suppose $\norm{P_n}\to\infty$ for products $P_n$ and pass to a
subsequence with $P_n/\norm{P_n}\to U$. The spectral radius bound
gives $\rho(U)=0$ and $\norm U=1$. In dimension two $U=ab^\top$
has rank one with $b^\top a=0$. For any $B\in\cB$,
$|\operatorname{tr}(BP_n)|\le2$, so $b^\top Ba=0$.
Hence $\R a$ is invariant under all $e^{tA_i}$, $t\ge\delta$.
Since $e^{\delta A_i}$ preserves this line bijectively, the line is
also invariant for all $t\ge0$ and then for $A_i$ by differentiation.
This contradiction proves boundedness.

Now $N(x)=\sup_P\norm{Px}$, including the empty product, is a norm
with $N(Bx)\le N(x)$ for $B\in\cB$. Let $K_0$ bound the norms of
all products, so $\norm x\le N(x)\le K_0\norm x$.

\textbf{Step 2. Strict contraction after finitely many factors.}
Suppose no length $m$ gives strict contraction for every product of
length $m$ in the induced $N$-norm. By compactness, as in
Lemma~\ref{lem:extreme}, we obtain an infinite trajectory of unit
$N$-norm at all endpoints. Each length is at least $\delta$ and
all are bounded above since both semigroups decay. No tail can be
constant. Merging runs of identical modes preserves equality at the
remaining endpoints. We now have alternating modes with lengths
$t_j$ still bounded above and unit exit vectors $x_j$.

If $t_j\to\delta$, take limits of translates starting with the same
mode. This gives an infinite alternating trajectory of unit endpoint
norm with every length equal to $\delta$. Its two-factor period
matrix has spectral radius less than one, a contradiction.

Otherwise for some $\eta>0$ infinitely many exits from the same
mode $A$ have $t_j\ge\delta+\eta$. Pass to a subsequence along which
$t_j\to t_*$, $x_{j-1}\to y$ and $x_j\to x$. Then
$x=e^{t_*A}y$ and $N(x)=N(y)=1$. The vector $x$ cannot be a real
eigenvector of $A$, since $y=e^{-t_* A}x$ would then have norm
greater than one. Thus $x,Ax$ are linearly independent.
The implicit function theorem applied to $(b,h)\mapsto b e^{hA}v$
near $(1,0)$ with $v$ near $x$ yields two such exits $j<k$ with
\[
                x_k=b e^{hA} x_j,\qquad b>0,\quad |h|<\eta .
\]
The length $t_j+h$ is admissible, so $N(e^{hA}x_j)\le1$.
Likewise $N(e^{-hA}x_k)\le1$ by the length $t_k-h$. These inequalities
give $b\ge1$ and $b\le1$, respectively. Hence $b=1$. Follow the
trajectory from exit $j$ to exit $k$, changing only the final duration
to $t_k-h$. It returns to $x_j$. Repeating it gives an admissible
periodic law with a nonzero fixed vector, again a contradiction.

\textbf{Step 3. A common bound in continuous time.}
Step~2 gives some $\ell$ for which the largest induced $N$-norm of
an $\ell$-factor product is $q_0<1$. Since $K_0q_0^k<1$ for large
$k$, we may take the least $m\ge1$ for which
\[
       q=\max_{B_1,\ldots,B_m\in\cB}\norm{B_m\cdots B_1}<1
\]
in the original norm. Here $q>0$ by invertibility of the flows.
Let $-2\eta<0$ be the largest real part of an eigenvalue of either
generator, and set
\[
        H=\sqrt{2}\left(1+\frac{\max_i\norm{A_i}_2}{\eta}\right),
        \qquad \vartheta=\frac{-\log q}{m\log H-\log q},
\]
where $\norm{\cdot}_2$ is the Euclidean operator norm.
Complex Schur triangularization gives
$\norm{e^{tA_i}}_2\le (1+t\norm{A_i}_2)e^{-2\eta t}$ by variation
of constants. Hence $\norm{e^{tA_i}}\le H e^{-\eta t}$.
For any $m$ complete intervals of total duration $t$, the transition
has norm at most
\[
       \min\{q,H^m e^{-\eta t}\}\le
       q^{1-\vartheta}(H^m e^{-\eta t})^\vartheta
       = e^{-\vartheta\eta t}.
\]
Grouping complete intervals into blocks of $m$ leaves at most $m-1$
factors and two truncated end intervals. Applying the single-mode
bound to these proves \eqref{eq:exp} with
$C=H^{m+1}$ and $\gamma=\vartheta\eta$.
\end{proof}

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra was used to assist with developing the mathematical
arguments, checking symbolic computations, and drafting and editing the
manuscript. The author takes responsibility for the mathematical claims
and the final content.

\end{document}